\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Dimension-Uniform Inverse Theorems and Pencil Decompositions for Equidistributed Linear Projections over Prime Fields},
  pdfauthor={Shiwei Chen},
  pdfsubject={Finite geometry and additive combinatorics},
  pdfkeywords={equidistributed projections, finite affine space, direction problem, inverse theorem, Ball-Gacs conjecture, multiplicative characters}
}

\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[prop]{Example}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F_p}
\newcommand{\G}{\mathbb F_p^\times}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\U}{\mathcal U}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Aff}{Aff}
\DeclareMathOperator{\Ext}{Ext}
\title[Equidistributed linear projections over prime fields]{Dimension-Uniform
Inverse Theorems and Pencil Decompositions for Equidistributed Linear
Projections over Prime Fields}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 19, 2026}

\begin{document}

\begin{abstract}
Fix a positive integer $m$ and $0<\delta\le 1$. Suppose that at least a
$\delta$ fraction of the nonzero linear forms on $\mathbb F_p^n$ take
each value exactly $m$ times on a multiset of $mp$ points. For all
sufficiently large primes $p$, uniformly in $n\ge 2$, the support lies
on at most $\lfloor m/\delta\rfloor$ affine lines. We decompose the
multiset exactly into whole lines and at most $m$ pencils whose weights
factor through a bounded multiplicative quotient. A finite compatibility
test, with one scalar per line direction, gives the density up to an
error of order $p^{-1/2}$. For $p$ points spanning fixed dimension $n$,
we obtain the sharp upper bound $n!(p-1)^{n-1}/n^n$ for the number of
bijective projections up to scaling and classify equality. The proof uses a second
moment for parallel sections of curves and a mixing estimate for
arbitrary selections of their rational points. A plane interpolation
argument also proves Conjecture 2.5 of Ball and G\'acs for every integer
$t\ge 2$.
\end{abstract}

\maketitle

\section{Introduction}

How much of a finite point configuration can one recover from the
knowledge that many of its one-dimensional projections are uniform?
A whole affine line projects bijectively whenever its direction survives
the projection. For odd $p$, take the origin and the nonzero squares on two axes. A projection is
bijective precisely when its two coefficients have opposite quadratic
classes. We show that for a bounded number of points per fiber, these
two constructions have a common generalization that accounts for every
configuration with a positive proportion of uniform projections.

Let $p$ be prime and $V=\F^n$, with $n\ge 2$. A multiset $S$ on $V$
is a function $w_S:V\to\Z_{\ge 0}$ of mass $|S|=\sum_x w_S(x)$.
For $\ell\in V^*$ write
\[
 S_\ell(y)=\sum_{\ell(x)=y}w_S(x).
\]
When $|S|=mp$, call a nonzero $\ell$ \emph{good} if
$S_\ell(y)=m$ for every $y\in\F$. Write
\[
 \U(S)=\{[\ell]\in\PP(V^*):\ell\text{ is good}\},\qquad
 \gamma(S)=\frac{(p-1)|\U(S)|}{p^n-1}.
\]
The density $\gamma(S)$ is the same for nonzero and projective forms.
We distinguish dual directions from line directions $\F v$ in $V$.
For $m=1$, a single good form forces distinct points.

\subsection{The inverse theorems}
Throughout the inverse statements put
\begin{equation}\label{eq:parameters}
 D=\lfloor m/\delta\rfloor,\qquad
 q=\lfloor 1/\delta\rfloor,\qquad H_0=\lcm(1,\ldots,q).
\end{equation}

\begin{mainthm}[Dimension-uniform positive-density inverse theorem]\label{thm:A}
For every integer $m\ge 1$ and every $0<\delta\le 1$ there is a
$p_0(m,\delta)$ such that for every prime $p\ge p_0(m,\delta)$ and
every $n\ge 2$, any multiset $S$ of mass $mp$ in $\F^n$ with
$\gamma(S)\ge\delta$ is supported on at most $D$ affine lines.
\end{mainthm}

To describe the weights, fix distinct lines $L_1,\ldots,L_k$ and write
$L_i=a_i+\F v_i$, choosing the \emph{same} nonzero vector on parallel
lines. Let $H\le\G$ have index $h$, and put $Q=\G/H$. A pencil at a
finite intersection point $z$ is specified by an integer $b_z>0$ and
functions
\[
 g_{zi}:Q\longrightarrow\Z_{\ge 0}\qquad (i\in I_z),
 \qquad I_z=\{i:z\in L_i\}.
\]
It has weight $b_z$ at $z$, weight $g_{zi}(tH)$ at $z+t v_i$ for
$t\ne 0$ and $i\in I_z$, and zero elsewhere. Denote it by $P_z$.
Different pencils can share a line. All contributions at a point
are added, including contributions from other pencils at a center.

\begin{mainthm}[Exact multiset pencil decomposition]\label{thm:B}
Under the hypotheses of Theorem~\ref{thm:A}, after increasing
$p_0(m,\delta)$ if necessary, one can choose $k\le D$ lines, one
subgroup $H$ of index $h\mid H_0$, and a set $Z$ of distinct finite
intersection points so that
\begin{equation}\label{eq:decomp}
 S=\sum_{i=1}^k r_i\1_{L_i}+\sum_{z\in Z}P_z,\qquad
 r_i\in\Z_{\ge0},\qquad \sum_i r_i+\sum_z b_z=m .
\end{equation}
There is a simultaneous choice of $s_i\in Q$, equal for parallel
lines, satisfying
\begin{equation*}\tag{*}\label{eq:compat}
 \sum_{i\in I_z}g_{zi}(u/s_i)=b_z
 \qquad (z\in Z,\ u\in Q).
\end{equation*}
One may take $h=\gcd(p-1,H_0)$ and $\min g_{zi}=0$. In particular,
there are at most $m$ nonempty pencils.

Conversely, for any such data of mass $mp$ with the budget
in~\eqref{eq:decomp}, let $a$ be the number of distinct line directions
and $N_Q$ the number of tuples in $Q^a$ satisfying~\eqref{eq:compat},
using one coordinate per direction. Then
\begin{equation}\label{eq:prob}
 \gamma(S)=\frac{N_Q}{h^a}+O_{D,H_0}(p^{-1/2}).
\end{equation}
The formula includes $N_Q=0$. One valid tuple gives positive density
bounded away from zero for large $p$.
\end{mainthm}

Averaging~\eqref{eq:compat} over $u$ gives $|P_z|=pb_z$.
The limiting test samples distinct directions independently even
for linearly dependent vectors. Reusing the scalar for a repeated
direction changes $1/4$ to $1/2$ in Section~\ref{sec:examples}.

\subsection{A sharp bound and an interpolation theorem}

\begin{mainthm}[Spanning sets in fixed dimension]\label{thm:C}
For $m=1$ in Theorem~\ref{thm:B}, $S$ is a whole line or a single
pencil, with its center in $S$ and its punctured rays unions of cosets
of $H$ in the chosen coordinates.

Fix $n\ge 2$. For all sufficiently large primes $p$ depending on $n$,
every affinely spanning $p$-point set $S\subset\F^n$ satisfies
\begin{equation}\label{eq:maximum}
 |\U(S)|\le \frac{n!}{p-1}\left(\frac{p-1}{n}\right)^n .
\end{equation}
Equality holds precisely when $n\mid p-1$ and $S$ is affinely
equivalent to
\[
 \{0\}\ \cup\ \bigcup_{i=1}^n e_i H_n ,
\]
where the $e_i$ are the standard basis vectors and $[\G:H_n]=n$.

Let $R_n(p)$ be the maximum of $\gamma(S)$ over these spanning sets
for $p>n$. Its upper limit along primes is $n!/n^n$. For $n\ge3$,
$R_n(p)$ tends to zero along any sequence of increasing primes on
which, for each fixed $M$, every divisor of $p-1$ at most $M$
eventually divides $2$. Such sequences exist.
\end{mainthm}

Thus~\eqref{eq:maximum} is sharp for $p\equiv1\pmod n$.
Section~\ref{sec:extreme} gives $R_n(p)$ up to $o_n(1)$ on all primes.
Uniformity of the sharp bound in growing dimension remains open here.

For $f\colon\F\to\F$ define the index
\[
 I(f)=\min\left\{i+j\mid i,j\ge0,\ \sum_{x\in\F}x^j f(x)^i\ne0
                   \text{ in }\F\right\}.
\]
Set $\epsilon=0$ for odd $I(f)$ and $\epsilon=1$ for even $I(f)$.
We use $x^0=1$ also at zero. The sum for $(i,j)=(0,p-1)$ is $-1$,
so $1\le I(f)\le p-1$.

\begin{mainthm}[Ball--G\'acs, Conjecture 2.5 of \cite{BG}]\label{thm:D}
For every prime $p$, every $f\colon\F\to\F$ and every integer $t\ge 2$,
if
\begin{equation}\label{eq:bg}
 I(f)>\frac{p-1-2\epsilon}{t}+t-2+\epsilon ,
\end{equation}
there is a nonzero polynomial over $\F$ of total degree at most
$t-1$ vanishing on the graph of $f$.
\end{mainthm}

Ball and G\'acs prove the cases $t=2,3$ and obtain a union of lines
under an additional rich-line hypothesis in \cite[Theorem 2.6]{BG}.
Theorem~\ref{thm:D} requires no such lines. Its numerical input is a
classical consequence of the Serre correspondence. We give both a
determinant proof, valid also on singular fibers, and the short bundle
argument in Section~\ref{sec:plane}.

\subsection{Relation to the direction problem}
For $p$ points in the plane, the kernels of the good forms are precisely
the directions missed by all secants. R\'edei and Megyesi's bound
\cite{Redei} and the equality theorem of Lov\'asz and Schrijver
\cite{LS} give the classical planar case of~\eqref{eq:maximum}.
The two-line coset constructions and their generalizations are
discussed in \cite{Szonyi,BGS}. G\'acs \cite{Gacs} treated a wider
range of direction counts. Sziklai \cite{SziklaiEq} describes equality
for $2s+1\le p$ points. Over general finite fields the results of
Blokhuis, Ball, Brouwer, Storme and Sz\H onyi \cite{BBBSS} and
Ball \cite{Ball} relate few determined directions to linearity over
a subfield. Recent work of Sziklai \cite{Sziklai} and Csajb\'ok
\cite{Csajbok} concerns the remaining even-characteristic case and
the odd-characteristic equality and stability questions, respectively.

For $mp$ points in the plane, the complementary directions are those
in which the intersection sizes vary. Lev's perfect directions
\cite{Lev} and the uncertainty inequalities of Bir\'o and Lev
\cite{BL} provide a Fourier perspective. For a set of $mp$ points,
Ghidelli \cite[Theorem 1.3]{Ghidelli} gives a cover by $m$ lines or at
least $\lceil(p+m+2)/(m+1)\rceil$ special directions. The second
alternative allows a positive fraction of good directions. Kiss and
Somlai \cite{KS} and Adriaensen, Csajb\'ok and Weiner \cite{ACW}
study, in particular, three exceptional directions. Adriaensen,
Sz\H onyi and Weiner \cite{ASW} connect modular special directions to
small codewords. Ghidelli, Kiss and Somlai \cite{GKS} and Wang
\cite{Wang} treat four exceptional directions. Theorems~\ref{thm:A}
and~\ref{thm:B} allow the number of exceptional directions to grow
linearly with $p$, even for fixed $m$ in the plane.

In dimension three, the permutation forms of Ball, G\'acs and Sziklai
\cite{BGS} are precisely the forms in an affine chart obtained by
fixing one coefficient in $f(x)+a g(x)+b x$. They obtained the leading
constant $2/9$ and a matching construction for $p\equiv1\pmod3$.
Here~\eqref{eq:maximum} gives $2(p-1)^2/9$ over the entire dual
projective plane and characterizes equality. Another higher-dimensional
direction problem counts parallel \emph{lines} meeting a set of
$p^{n-1}$ points once each, as in the survey \cite{DeBeule} and the
bounded-degree results for $p^2$-point graphs in \cite{Bartoli}.
Our fibers are hyperplanes and the mass is $mp$.

\subsection{Proof outline}
Vanishing moments first give a plane curve of bounded degree.
Two obstacles remain even in the plane. A curve can have many rational
points that were never selected, and good projections might be highly
atypical among all projections. We control missed fibers of whole
nonlinear components by realizing two parallel affine sections as a
single hyperplane section in one higher dimension. A separate estimate
on the affine group applies to arbitrary weights on the selected points.
Together these force all the weight onto lines. A bounded witness for
failure of a line cover then transfers the result to arbitrary $n$.

The passage from a cover to an exact sum uses two tests of the fiber
counts. Multiplicative characters detect patterns around a finite
intersection. Additive characters rule out a contribution from a
common point at infinity. Averaging the fiber equation along each
line recovers a sum of functions on small cyclic quotients with a
vanishing mean square error. The occurrence of every joint coset
pattern forces integral summands and compatibility at every center.
A final moment argument removes all exceptional points.

\section{A plane inequality and the graph problem}\label{sec:plane}

A relation among evaluations with every coefficient nonzero implies
the Cayley--Bacharach property in the given degree. In the plane the
relation gives a useful inequality for the least degree of a curve
through the entire support. For related results on small linked
configurations see Couvreur \cite[Theorem 3.8]{Couvreur}. Related
questions in projective space, under different hypotheses on the field,
configuration or degrees, are treated in
\cite{Picoco,Banerjee,LeLinh}.

\begin{prop}[Weighted plane inequality]\label{prop:plane}
Let $Z$ be a set of $N>0$ distinct affine plane points over a field
$K$. Suppose that $w_z\in K^\times$ and
\begin{equation}\label{eq:relation}
 \sum_{z\in Z}w_z P(z)=0 \qquad (\deg P\le k)
\end{equation}
for an integer $k\ge0$. If $d$ is the least total degree of a nonzero
polynomial vanishing on $Z$, then
\begin{equation}\label{eq:cb}
 N\ge d(k+3-d).
\end{equation}
In particular, if $t$ is a positive integer and $N<t(k+3-t)$,
then $d<t$.
\end{prop}

\begin{proof}
Evaluation ranks are unchanged by extending scalars, so we may work
over an algebraic closure. Fix a least-degree equation $F$. Choose
coordinates in which the $x$-coordinates $x_z$ of the points
$z=(x_z,y_z)$ are distinct and the degree-$d$ part of $F$ does not
vanish in the vertical direction. This excludes only finitely many
directions. After scaling, $F$ is monic of degree $d$ in $Y$.

Put $P_0(X)=\prod_{z\in Z}(X-x_z)$ and form the polynomial
\begin{equation}\label{eq:divided}
 Q(X,Y)=\sum_{z\in Z} w_z\frac{P_0(X)}{X-x_z}
                 \frac{F(X,Y)-F(X,y_z)}{Y-y_z}.
\end{equation}
For $j\ge0$, the polynomial $\sum_z w_z y_z^j P_0(X)/(X-x_z)$
has degree at most $N-k-2+j$. Indeed, after division by $P_0$,
the coefficient of $X^{-i-1}$ at infinity is
$\sum_z w_z x_z^i y_z^j$, zero for $i+j\le k$. For $j>k$ the
trivial bound $N-1$ suffices. The coefficient of $y_z^j$ in the
divided difference has total degree at most $d-1-j$ in $X,Y$.
Consequently
\begin{equation}\label{eq:Q}
 \deg Q\le N+d-3-k,\qquad
 Q(x_z,Y)=w_zP_0'(x_z)\frac{F(x_z,Y)}{Y-y_z}.
\end{equation}

We claim that $F$ and $Q$ are coprime. Each irreducible factor $J$
of $F$ has positive $Y$-degree and is monic after scaling. By
minimality, $F/J$ is nonzero at some $z\in Z$. If $J$ divided $Q$,
multiplying~\eqref{eq:Q} by $Y-y_z$ and cancelling $J(x_z,Y)$
would imply $(F/J)(x_z,y_z)=0$. Monicity makes this cancellation
legitimate on every fiber.

Let $M(X)$ be the matrix of multiplication by $Q$ on the free
$K[X]$-module $K[X,Y]/(F)$ in the basis $1,Y,\ldots,Y^{d-1}$.
Its determinant is nonzero by coprimality over $K(X)$. Reduction
modulo $F$ never raises total degree, so with indices starting at
zero we have $\deg_X M_{ij}\le\deg Q+j-i$. This bounds the degree
of the determinant by $d\deg Q$.

In the fiber algebra at $x_z$ the class of $Q(x_z,Y)$ is nonzero
by~\eqref{eq:Q}, since it has degree $d-1$ with nonzero leading
coefficient. Multiplication by $Y-y_z$ kills this class. Its multiples
therefore span a space of dimension exactly one, even when $y_z$ is
a multiple root. Constant row operations leave $d-1$ rows divisible
by $X-x_z$. As the $x_z$ are distinct, $P_0^{d-1}\mid\det M$.
Thus
\[
 N(d-1)\le\deg\det M\le d(N+d-3-k),
\]
which rearranges to~\eqref{eq:cb}.

It remains to exclude the larger root of the quadratic. Let $H(s)$ be
the rank of evaluation in degrees at most $s$. The diagonal pairing
with entries $w_z$ is nondegenerate, and~\eqref{eq:relation} gives
$H(a)+H(b)\le N$ for $a+b=k$. For $s<d$ we have
$H(s)=\binom{s+2}{2}$. If $k=2s$ and $d>s$, then
$N\ge 2\binom{s+2}{2}=(s+1)(s+2)$. If $k=2s+1$ and $d>s+1$, then
$N\ge\binom{s+2}{2}+\binom{s+3}{2}=(s+2)^2$. In either case this
is the integer maximum of $u(k+3-u)$. The strict hypothesis on $N$
therefore puts $d$ on the increasing side, where~\eqref{eq:cb}
implies $d<\min(t,k+3-t)$.
\end{proof}

\begin{rem}[Serre correspondence]\label{rem:serre}
The numerical inequality follows directly from the
classical rank-two construction, as in
\cite[Theorem 5.1.1]{HL} and \cite[Theorem 2.1]{CHK}.
Over the algebraic closure view $Z$ as a reduced subscheme of
$\PP^2$ and set $c=k+3$. Apply $\operatorname{Hom}(-,\mathcal O)$
to the ideal sequence twisted by $c$. Since
$H^1(\mathcal O(-c))=0$, Serre duality identifies
$\Ext^1(\mathcal I_Z(c),\mathcal O)$ with the kernel of
\[
 H^0(\mathcal O_Z(k))^*\longrightarrow H^0(\mathcal O(k))^* .
\]
Using the affine trivialization, the relation~\eqref{eq:relation}
gives an extension
\[
 0\longrightarrow\mathcal O\longrightarrow E
   \longrightarrow\mathcal I_Z(c)\longrightarrow0 .
\]
Every local component is nonzero. At each point the Koszul resolution
of the ideal generated by two local parameters represents a generator
of the local extension group. A nonzero scalar multiple has free
middle term as well. Thus $E$ is locally free in every characteristic,
with $c_1(E)=c$ and $c_2(E)=N$ in the usual numerical notation.
A least-degree equation lifts to a section of $E(d-c)$ because
$H^1(\mathcal O(d-c))=0$. A divisorial zero could be divided out,
leaving a nonzero image in a smaller degree of $\mathcal I_Z$,
contrary to minimality. The remaining zero scheme is finite or empty,
of length
\[
 0\le c_2(E(d-c))=N+c(d-c)+(d-c)^2=N-d(c-d).
\]
This recovers~\eqref{eq:cb}. The determinant computes the same bound
without vector bundles.
\end{rem}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Take $I=I(f)$, $k=I-1$ and $N=p$, with all weights equal to one.
The definition of $I$ gives~\eqref{eq:relation}, and~\eqref{eq:bg}
implies
\[
 t(k+3-t)=t(I+2-t)>p-1+(t-2)\epsilon .
\]
This integer is at least $p$. If it is exactly $p$, primality and
$t\ge2$ give $t=p$ and $I=p-1$. The interpolating polynomial for
$f$ has degree at most $p-1$, so its graph equation suffices. Otherwise
Proposition~\ref{prop:plane} gives an equation of degree at most $t-1$,
defined over $\F$ by equality of evaluation ranks. Multiplication by
a suitable monomial gives degree exactly $t-1$ if desired.
\end{proof}

\begin{ex}[Strictness]\label{ex:grid}
Take a rectangular grid of $a$ by $b$ distinct nodes, $2\le a\le b$,
with monic node polynomials $U$ and $W$. Give $(u,v)$ weight
$1/(U'(u)W'(v))$. Univariate interpolation gives zero for all moments
of degree at most $k=a+b-3$ and one for $X^{a-1}Y^{b-1}$.
The least degree is $a$, since a polynomial of smaller degree vanishing
on the grid vanishes first on each row and then identically by
interpolation in the other variable. Thus $N=a(k+3-a)$, ruling out
a weak inequality in the last assertion of Proposition~\ref{prop:plane}.
\end{ex}

\section{From uniform projections to a line cover}\label{sec:cover}

\subsection{Moments}
We record the moment argument also for signed weights. This will let
us recover a multiset exactly from an approximation in the proof of
Theorem~\ref{thm:B}.

\begin{lem}\label{lem:moments}
Let $w:V\to\Z$ have constant fiber sums for each form in a family
$B\subset V^*\setminus\{0\}$, with the constant allowed to depend on
the form. If $0\le h\le p-2$ and $|B|>hp^{n-1}$, then
$\sum_x w(x)P(x)=0$ in $\F$ for every polynomial $P$ of degree at
most $h$. In the plane it suffices that $B$ represent more than $h$
distinct projective forms.
\end{lem}

\begin{proof}
For $0\le j\le h$ the homogeneous polynomial in $u\in V^*$
\[
 M_j(u)=\sum_x w(x)u(x)^j
\]
vanishes on $B$ because $\sum_{t\in\F}t^j=0$ in $\F$. A nonzero
polynomial of degree at most $j$ has at most $jp^{n-1}$ zeros.
Indeed, if its degree in the last variable is $b$, its leading
coefficient has at most $(j-b)p^{n-2}$ zeros by induction, and
each other specialization contributes at most $b$ roots. In the
plane a nonzero binary form of degree $j$ has at most $j$ projective
roots, by dehomogenizing and accounting for infinity. Thus $M_j$
vanishes identically. Its multinomial coefficients are units since
$j<p$, giving all the asserted moments.
\end{proof}

Let $0<\eta\le1$ and suppose first that $S$ is planar and
$g=|\U(S)|\ge\eta(p+1)$. A good form bounds each weight by $m$.
For $p>m$ every occupied point has nonzero weight in $\F$. Put
\[
 k=\min(g-1,p-2),\qquad D_\eta=\lfloor m/\eta\rfloor,\qquad t=D_\eta+1 .
\]
Since $t\eta>m$ and $k\ge\eta p-2$, we have
$t(k+3-t)>mp\ge|\supp S|$ for large $p$. Lemma~\ref{lem:moments}
and Proposition~\ref{prop:plane} put the support on a curve of
degree at most $D_\eta$. In the following two estimates $d_0$ denotes
a fixed upper bound on degree.

\subsection{Two parallel sections}
Let $C$ be a reduced union of absolutely irreducible nonlinear affine
plane curves defined over $\F$, of total degree at most $d_0$. Set
\[
 h_C([\ell])=\frac1p\#\{t\in\F:C(\F)\cap\{\ell=t\}=\varnothing\},
 \qquad
 \rho_C=\prod_{J}\frac{D_{\rm der}(\deg J)}{(\deg J)!},
\]
where $J$ runs over the components and $D_{\rm der}(e)$ counts the
fixed-point-free permutations of $e$ letters. For the empty union
both quantities are one. As $\deg J\ge2$, $\rho_C$ has a positive
lower bound depending only on $d_0$.

\begin{lem}[Parallel sections]\label{lem:parallel}
For a uniform projective form in the plane,
\begin{equation}\label{eq:parallel}
 \E_{[\ell]}\bigl(h_C([\ell])-\rho_C\bigr)^2=O_{d_0}(p^{-1/2}).
\end{equation}
In particular, all but $O_{d_0}(\sqrt p)$ directions miss $C(\F)$
on at least $\rho_C p/2$ fibers.
\end{lem}

\begin{proof}
We may assume $C$ is nonempty. Use the projective closure of $C$ in
$\PP^2$ and the projective closure in $\PP^3$ of
\[
 (C\times\{0\})\ \cup\ (C\times\{1\}).
\]
The components in the latter curve are distinct, even when their
closures meet at infinity.

We recall the precise input from Entin \cite[Theorem 1 and
Proposition 2.1]{Entin}. For a projective curve in odd characteristic
with absolutely irreducible components defined over the base field,
it suffices for quasireflexivity that a generic point on each component
be a nonflex. For such a curve over $\F$, the Frobenius cycle types
of a random transverse hyperplane section have the law of independent
uniform permutations on the respective component degrees, up to
$O(p^{-1/2})$ in each class probability. The proportion of
nontransverse hyperplanes is $O(1/p)$. The constants depend only on
the projective dimension and total degree, here bounded by $3$ and
$2d_0$.

We check the contact condition. Work over the algebraic closure on
the normalization of one component of degree $e$. Choose a nonconstant
plane coordinate $x$ as separating variable. The degree of its map
to the projective line is at most $e<p$, hence the map is separable.
For an irreducible equation $F(x,y)=0$ the tangent slope is
$s=dy/dx=-F_x/F_y$. The two partials of the homogeneous equation give
a pencil of degree $e-1$, so the pole divisor of $s$ has degree at most
$e(e-1)$ after removal of base points. At a general smooth point
$x-x_0$ is a parameter and the quadratic coefficient of $y$ is
$\frac12\,ds/dx$ there. Generic flexes would give $ds=0$. A
nonconstant function with zero differential induces an inseparable
map of degree at least $p$, impossible when $p>e(e-1)$. If $s$ is
constant, $y-sx$ has zero differential and pole degree at most $e$,
so it too is constant, contradicting nonlinearity. A general tangent
hyperplane in the space construction cuts the component plane in
the tangent line, preserving this contact order.

For a random projective line the probability of no rational point
on the section is therefore $\rho_C+O_{d_0}(p^{-1/2})$. For a
random projective hyperplane in the space construction it is
$\rho_C^2+O_{d_0}(p^{-1/2})$. In each case one sums the classes
having no fixed points on any component. Disregarding intersections
at infinity costs $O_{d_0}(1/p)$, since there are boundedly many
geometric points there and each imposes at least one linear condition.

In affine coordinates write the hyperplane as $uX+vY+wZ=t$.
Excluding $(u,v)=(0,0)$ costs $O(1/p)$, also in the analogous
plane calculation. Normalize $(u,v)$ once per projective direction.
For each direction the pair $(t,w)$ is uniform on $\F^2$, and
\[
 (t,w)\longmapsto(t,t-w)
\]
is a bijection. The two offsets are consequently independent given
the direction. The probabilities above give $\E h_C$ and $\E h_C^2$,
respectively, within the stated errors. Expanding the square
proves~\eqref{eq:parallel}, and the last assertion follows by
Markov's inequality.
\end{proof}

The second moment is what allows us to restrict the estimate to a
prescribed positive fraction of directions. To deal with a selection
of the points on $C$, we next compare its projections with those of
a multiset on a line.

\subsection{Mixing against a line}

\begin{lem}\label{lem:mix}
Let $X$ have weights in $[0,m]$ on any subset of the rational points
of a nonlinear absolutely irreducible plane curve of degree at most
$d_0$. Let $Y$ have weights in $[0,m]$ on a line $L$ disjoint from
$\supp X$. For any family $B$ of at least $\eta p$ projective forms,
\begin{equation}\label{eq:mix}
 \E_{[\ell]\in B}\sum_t X_\ell(t)Y_\ell(t)
   =\frac{|X||Y|}{p}+O_{d_0,m,\eta}(p^{3/4}).
\end{equation}
\end{lem}

\begin{proof}
Take coordinates $(a,b)$ with $L=\{b=0\}$. Apart from one direction
we can write $\ell(a,b)=a+\lambda b$. For the omitted form the sum
is $O_{d_0,m}(p)$ before averaging, since any line contains at most
$d_0$ points of the curve. Also $|X|,|Y|=O_{d_0,m}(p)$ by slicing.

Identify $(a,b)$ off $L$ with the permutation $g(t)=a+bt$ in
$G=\Aff_1(\F)$ and let $w(g)$ be its weight in $X$. Define
\[
 e(h)=\sum_{g\in G}w(hg)w(g).
\]
We first show that
\begin{equation}\label{eq:energyG}
 \sum_{h\in G}e(h)^2=O_{d_0,m}(p^2).
\end{equation}
Left translation by $h(t)=c+st$ acts on parameters as
$(a,b)\mapsto(c+sa,sb)$. If $h$ does not stabilize the curve,
B\'ezout's theorem gives $e(h)\le m^2d_0^2$. All such terms together
contribute at most $m^2d_0^2|X|^2$ to~\eqref{eq:energyG}, since
$\sum_h e(h)=|X|^2$.

There are only $O_{d_0}(1)$ stabilizers. Indeed, a nonidentity
translation would give an orbit of $p$ collinear geometric points,
impossible for $p>d_0$. Thus each scale $s$ occurs at most once.
For $s\ne1$, move the fixed point $(c/(1-s),0)$ to the origin.
The irreducible equation is invariant up to a scalar under dilation
by $s$. It has two nonzero homogeneous parts of different degrees,
since a homogeneous binary form splits into linear factors over the
algebraic closure. Their degree difference shows that the order of
$s$ is at most $d_0$. There are at most $\sum_{j=1}^{d_0}j$ such
scales. Using $e(h)\le m|X|$ for stabilizers proves~\eqref{eq:energyG}.

Let $\pi(g)f(t)=f(g^{-1}t)$ on complex mean-zero functions on $\F$,
with counting norm, and put $T=\sum_g w(g)\pi(g)$. This representation
is irreducible. Translations have distinct character spaces and
dilations act transitively on the nontrivial characters. We have
$TT^*=\sum_h e(h)\pi(h)$. Schur orthogonality gives
\[
 \|T\|_{\rm op}^4\le\|TT^*\|_{\rm HS}^2
 \le\frac{|G|}{p-1}\sum_h e(h)^2=O_{d_0,m}(p^3).
\]
Indeed, the matrix entries of $\pi$ in an orthonormal basis are
orthogonal functions of $h$ of squared counting norm $|G|/(p-1)$,
so the second inequality is Bessel's inequality.

Let $\Lambda$ be the set of parameters $\lambda$ retained from $B$
and identify $Y$ with its weights on the first coordinate. The sum of
the cross counts over $\Lambda$ is
$\sum_g w(g)\sum_{\lambda\in\Lambda}Y(g\lambda)$.
Splitting both $\1_\Lambda$ and $Y$ into constant and mean-zero parts
gives the contribution $|\Lambda||X||Y|/p$ from constants. The
remaining pairing is bounded by $\|T\|_{\rm op}$ times the two
mean-zero norms, each $O_m(\sqrt p)$. Division by $|B|$ and inclusion
of the possible omitted direction give~\eqref{eq:mix}.
\end{proof}

\subsection{Eliminating nonlinear components}
Factor the plane equation obtained above over the algebraic closure
and discard repetitions. A component not defined over $\F$ meets a
distinct Frobenius conjugate at every rational point on it. B\'ezout's
theorem leaves only $O_{D_\eta}(1)$ rational points from such components
outside the components defined over $\F$.

Write $S=X+Y$, assigning to $Y$ all weights on the $\F$-line
components and to $X$ everything else. Partition $Y$ among these
lines, and $X$ among the absolutely irreducible nonlinear components
defined over $\F$ and the remaining isolated points. Assign each
point only once. Apply Lemma~\ref{lem:mix} to each curve-line pair
with $B=\U(S)$. The isolated points contribute $O_{D_\eta,m}(1)$ per
good direction, because $Y_\ell(t)\le m$ there. Their contribution
to the main term is also bounded. Thus~\eqref{eq:mix} holds for the
whole pair $X,Y$.

Put $\mu=|X|/p$. Since $X_\ell(t)+Y_\ell(t)=m$ for every good form,
\begin{align}
 \E_B\sum_t (X_\ell(t)-\mu)^2
 &=\frac{|X||Y|}{p}-\E_B\sum_t X_\ell(t)Y_\ell(t)\notag\\
 &=O_{m,\eta}(p^{3/4}).\label{eq:varX}
\end{align}
For the union $C$ of the nonlinear components defined over $\F$,
Lemma~\ref{lem:parallel} gives at least $c_{D_\eta}p$ empty fibers
of $X$ on a $1-o(1)$ fraction of $B$, even after allowing for the
isolated points. These fibers alone contribute at least
$c_{D_\eta}p\mu^2$ in each such direction. It follows that
$|X|=O_{m,\eta}(p^{7/8})$.

If $x\in\supp X$, multiply the equations of the line components
defined over $\F$ by one affine linear factor through each other
point of $\supp X$, choosing each factor nonzero at $x$. The result
has degree at most $D_\eta+|X|-1<k$ for large $p$. Its weighted sum
is nonzero in $\F$, contradicting Lemma~\ref{lem:moments}. This proves
the planar line cover, including the case when $C$ is empty.

\subsection{A witness of bounded size}

\begin{lem}\label{lem:witness}
If a finite set in an affine space cannot be covered by $D$ lines,
some subset of size bounded only in terms of $D$ has the same property.
\end{lem}

\begin{proof}
With $b$ lines left, if some line contains at least $b+1$ of the
remaining points, record $b+1$ of them and remove the entire line.
Any cover of the recorded points by $b$ lines must include this
line, since a different line covers at most one of them. The
remaining set has no cover by $b-1$ lines. Continue with $b-1$.
If no such line exists, each line covers at most $b$ points.
Record the entire remaining set when it has size at most $b^2$, and
otherwise record any $b^2+1$ points. Either choice witnesses failure
of a $b$-line cover. At $b=0$ record one remaining point. Reading
the forced choices backwards proves the assertion, with size at most
$D^2+1+\sum_{b=1}^D(b+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Choose $0<\eta<\delta$ sufficiently close to $\delta$ that
$D_\eta=D$. For a uniform surjective linear map
$\pi:V\to\F^2$, let $\pi_*S$ have the sum of all weights in each
fiber. Pullback of a fixed nonzero plane form is uniform on the
nonzero forms of $V$, by symmetry. Thus
\[
 \E_\pi\gamma(\pi_*S)=\gamma(S)\ge\delta,\qquad
 \Pr_\pi(\gamma(\pi_*S)\ge\eta)\ge\frac{\delta-\eta}{1-\eta}.
\]
On this event the planar result gives a cover by $D$ lines.

Suppose a cover fails in $V$, and choose the witness from
Lemma~\ref{lem:witness}. Under an unconditioned uniform two-row
matrix, one nonzero difference maps to zero with probability $p^{-2}$.
Two independent differences lose rank with probability
$1-(1-p^{-2})(1-p^{-1})$. Conditioning on surjectivity costs a factor
at most $((1-p^{-2})(1-p^{-1}))^{-1}$ for every $n\ge2$, by considering
the first two columns. A union bound shows that with probability
$1-O_D(1/p)$ the witness stays distinct and all its noncollinear
triples stay noncollinear. Any cover of its image would lift to a
cover of the witness, since each group on a projected line is collinear
in $V$. This contradicts the positive lower bound above for large $p$.
Only the bounded witness enters the probability estimate.
\end{proof}

\section{Two character estimates}\label{sec:characters}

In the rest of the paper averages and $L^2$ norms on finite sets use
normalized counting measure unless specified. On a finite abelian
group $A$ we use the coefficients
$\widehat f(\chi)=\E_{x\in A}f(x)\overline{\chi(x)}$.
Write $e_p(x)=\exp(2\pi\mathrm i x/p)$, using any integer representative.
Multiplicative characters on $\G$ are extended by zero at zero.

\begin{lem}[Coset patterns]\label{lem:patterns}
Let $v_1,\ldots,v_s$ be pairwise nonproportional nonzero vectors of
$V$. For multiplicative characters $\chi_i$, at least one nontrivial,
\begin{equation}\label{eq:directions}
 \left|\E_{\ell}\prod_{i=1}^s\chi_i(\ell(v_i))\right|
       =O_s(p^{-1/2}),
\end{equation}
where $\ell$ is uniform on forms with every displayed slope nonzero.
The constant is independent of $n$ and of the character orders.
For a subgroup $H$ of index $h$, any specified tuple of labels
$\ell(v_i)H$ occurs with probability $h^{-s}+O_s(p^{-1/2})$.

For distinct $c_1,\ldots,c_s\in\F$ the same statements hold with
$\ell(v_i)$ replaced by $t-c_i$ for uniform $t$ outside these centers.
\end{lem}

\begin{proof}
Use the multiplicative character bound of Weil
\cite{Weil} in the distinct-root form of \cite[Theorem 5.41]{LN}.
For a character of order $a>1$ and a polynomial with $r$ distinct
geometric roots which is not a constant times an $a$th power, the
complete sum has absolute value at most $(r-1)\sqrt p$. Express all
$\chi_i$ as powers of a single primitive character of $\G$ and
reduce the exponents to $[0,p-2]$. At any distinct root with a
nonzero exponent the multiplicity precludes a $(p-1)$st power.
The estimate for $t-c_i$ follows, allowing $O_s(1)$ terms for the
omitted roots of trivial factors.

For $p>s$ choose $\lambda\in V^*$ nonzero on every $v_i$ by excluding
$s$ hyperplanes. Average on the lines $\ell=u+t\lambda$. The roots
$-u(v_i)/\lambda(v_i)$ in $t$ are pairwise distinct except for an
$O_s(1/p)$ fraction of $u$, since each coincidence imposes a nonzero
linear condition by nonproportionality. The one-variable estimate
and the $O_s(1/p)$ cost of discarding zero slopes prove
\eqref{eq:directions}. For the label assertions expand each coset
indicator in the $h$ characters trivial on $H$, each coefficient
having modulus $1/h$. The trivial term contributes $h^{-s}$ and
the other terms have total absolute coefficient sum at most one.
\end{proof}

\begin{lem}[Small values of sparse character sums]\label{lem:sparse}
Let $p\to\infty$ through primes, and let $W_p$ be vector spaces over
$\F$ of arbitrary finite dimensions. Fix $s$ and let
\[
 F_p(x)=\sum_{j=1}^s d_j\psi_j(x)
\]
be sums of distinct additive characters on $W_p$ with uniformly
bounded complex coefficients. If $F_p$ tends to zero in probability
on sets of density bounded below, then $\max_j|d_j|=o(1)$.
\end{lem}

\begin{proof}
Otherwise, on a subsequence $|d_1|\ge c>0$ and there are sets $A_p$
of density at least $\alpha>0$ on which $|F_p|\le\varepsilon_p$,
with $\varepsilon_p\to0$. Such sets follow by letting the tolerance
decrease sufficiently slowly. Induct on $s$. The case $s=1$ is
immediate. For $s>1$, the average density of $A_p\cap(A_p-u)$ over
$u$ is at least $\alpha^2$. The ratio $\psi_1/\psi_s$ is uniform on
the $p$th roots of unity. For a sufficiently small fixed $\tau>0$,
the shifts with $|\psi_1(u)-\psi_s(u)|<\tau$ have density less than
$\alpha^2/2$ for large $p$. Some remaining shift has intersection
density at least $\alpha^2/2$. On that intersection,
\[
 |F_p(x+u)-\psi_s(u)F_p(x)|\le2\varepsilon_p.
\]
The last term cancels and the first coefficient has modulus at least
$c\tau$, contradicting induction. On an affine space one can choose
an origin and absorb the constant phases into the coefficients.
\end{proof}

\section{Recovering the multiset on its lines}\label{sec:recover}

We prove Theorem~\ref{thm:B}. Suppose its decomposition fails along
a sequence of primes $p\to\infty$ with $m,\delta$ fixed and $n$
allowed to vary. By Theorem~\ref{thm:A} choose a minimal cover by
$k\le D$ lines $L_i=a_i+\F v_i$, using the same vector on parallel
lines. Pass to a subsequence on which $k$, the parallel classes and
the incidences of the distinct finite intersection points are fixed.
Denote the set of these points by $Z_0$. For $i\in I_z$ define
$c_{zi}$ by $z=a_i+c_{zi}v_i$.

Assign the entire weight at each occupied point to one covering line.
The resulting functions $w_i(t)$ on $a_i+t v_i$ take values in
$\{0,\ldots,m\}$. Let $B$ consist of the good forms for which all
slopes $\ell(v_i)$ are nonzero and all images of distinct points of
$Z_0$ are distinct. The excluded conditions are boundedly many
hyperplanes in $V^*$, so
\begin{equation}\label{eq:Bdensity}
 |B|/p^n\ge\delta-O_D(1/p).
\end{equation}
In particular, mean square bounds on unrestricted forms persist on
$B$ at a bounded cost. This also applies on a slice $\ell(v)=1$
for a supporting direction $v$, since $B$ is invariant under
multiplication by $\G$ and has no zero slope on $v$.

\subsection{Step 1. Testing at a finite center}
For $z\in Z_0$ and a nontrivial multiplicative character $\chi$, put
\[
 A_{zi}(\chi)=p^{-1}\sum_{t\in\F}w_i(t)\chi(t-c_{zi})
       \qquad (i\in I_z).
\]
Multiply the fiber equation $S_\ell(y)=m$ by
$\chi(y-\ell(z))$ and average over $y$. The right side vanishes.
The incident lines contribute
\begin{equation}\label{eq:incident}
 \sum_{i\in I_z}A_{zi}(\chi)\chi(\ell(v_i)).
\end{equation}
For $i\notin I_z$ the contribution, up to the unit factor
$\chi(\ell(v_i))$, is $p^{-1}\sum_t w_i(t)\chi(t-r)$ with
$r=\ell(z-a_i)/\ell(v_i)$. As $z-a_i$ and $v_i$ are independent,
$r$ is uniform before restriction to $B$ conditional on nonzero
slope. For two distinct shifts $t,t'$,
\[
 \E_r\chi(t-r)\overline{\chi(t'-r)}=-1/p,
\]
by the bijection $r\mapsto(t-r)/(t'-r)$ from
$\F\setminus\{t'\}$ onto $\F\setminus\{1\}$. The diagonal value
is $1-1/p$. Thus the mean square is at most
$p^{-2}\sum_t w_i(t)^2\le m^2/p$. Summing the bounded number of
terms and using~\eqref{eq:Bdensity}, the $L^2(B)$ norm
of~\eqref{eq:incident} is $O_{m,\delta}(p^{-1/2})$ uniformly in $\chi$.

We claim that
\begin{equation}\label{eq:largeorder}
 \max_{z,\ i\in I_z,\ \operatorname{ord}\chi>q}|A_{zi}(\chi)|=o(1),
 \qquad q=\lfloor1/\delta\rfloor,
\end{equation}
where an empty maximum is zero. If this fails, fix the incidence
indices on a subsequence and choose characters for which the
coefficient vector tends to a nonzero vector $A$. Their orders
either stabilize at some $a>q$ or tend to infinity. The vectors of
phases $\chi(\ell(v_i))$ at the center are indexed by distinct
directions. For unrestricted forms with these slopes nonzero,
Lemma~\ref{lem:patterns} gives convergence in law in the first case
to independent uniform $a$th roots of unity. In the second case the
limit consists of independent uniform points on the unit circle.
Indeed, for any fixed nonconstant Laurent monomial the character
orders eventually exceed every absolute exponent, so its expectation
tends to zero by~\eqref{eq:directions}. Trigonometric polynomial
approximation gives weak convergence.

For either limiting random vector $U$, conditioning on all but a
coordinate with nonzero coefficient gives
\[
 \Pr\left(\sum_i A_iU_i=0\right)
 \le \begin{cases}1/a&\text{for fixed order},\\
                   0&\text{for growing order}.\end{cases}
\]
Both bounds are strictly less than $\delta$. But for every fixed
$\varepsilon>0$ the closed set $|\sum_i A_iU_i|\le\varepsilon$
has limiting probability at least $\delta$ under the limit law.
Indeed the prelimit probability has lower limit at least $\delta$
by~\eqref{eq:Bdensity}, convergence of the coefficients and the
$L^2(B)$ estimate, and weak convergence bounds its upper limit by
the measure of the closed set. Letting $\varepsilon$ decrease to
zero proves~\eqref{eq:largeorder} by contradiction.

\subsection{Step 2. Testing a parallel class}
Fix a line direction $v$ from the cover, normalize $\ell(v)=1$,
and test $S_\ell(y)=m$ against $e_p(\xi y)$ for $\xi\ne0$. Write
$C_i(\xi)=p^{-1}\sum_t w_i(t)e_p(\xi t)$. For $v_i$ nonparallel to
$v$ the slope $\ell(v_i)$ is uniform on the unrestricted slice,
so the squared mean of the absolute contribution is
\[
 \E_{\ell(v)=1}|C_i(\xi\ell(v_i))|^2
   =p^{-1}\sum_{\nu\in\F}|C_i(\nu)|^2\le m^2/p
\]
by Parseval. The parallel contribution is
\[
 \sum_{i:v_i=v} C_i(\xi)e_p(\xi\ell(a_i)).
\]
It tends to zero in $L^2$ on the good part $B$ of the slice, uniformly
in $\xi$. The characters of the translation space of the slice are
distinct here, since $a_i-a_j\notin\F v$ for different parallel lines.
Applying Lemma~\ref{lem:sparse} to any sequence of offending frequencies
gives
\begin{equation}\label{eq:add}
 \max_{i,\ \xi\ne0}|C_i(\xi)|=o(1).
\end{equation}

\subsection{Step 3. Averaging along a supporting line}
Match points on $L_j$ to those on $L_i$ by their common $\ell$-value.
For $\ell\in B$ the resulting bijection of parameters is
\[
 M_{ij,\ell}(t)=\frac{\ell(a_j-a_i)+t\ell(v_j)}{\ell(v_i)}.
\]
Pulling back the fiber equation along $L_j$ and averaging gives the
pointwise identity
\begin{equation}\label{eq:pull}
 w_j(t)+\sum_{i\ne j}\E_{\ell\in B}w_i(M_{ij,\ell}(t))=m .
\end{equation}
We analyze the three possible positions of the two lines.

\smallskip
\noindent\emph{Skew lines.}
The vectors $v_i,v_j,a_j-a_i$ are independent. Before conditioning
on $B$, with both slopes nonzero, $M_{ij,\ell}$ is therefore uniform
on $\Aff_1(\F)$. Its law on $B$ has bounded density relative to this
uniform law by~\eqref{eq:Bdensity}. For mean-zero $f,g$ on $\F$,
two-transitivity gives
\begin{equation}\label{eq:twotrans}
 \E_M|\langle f,g\circ M\rangle|^2
  =\frac{\|f\|_2^2\|g\|_2^2}{p-1}
\end{equation}
for uniform $M$. Indeed, in the expanded square the mean of
$g(Mt)\overline{g(Mt')}$ is $\|g\|_2^2$ for $t=t'$ and
$-\|g\|_2^2/(p-1)$ otherwise. Apply Cauchy--Schwarz to the
conditioned mean of the pairing with $g=w_i-\E w_i$ and take the
supremum over mean-zero unit vectors $f$. The averaged term
in~\eqref{eq:pull} differs from $\E w_i$ by $O_{m,\delta}(p^{-1/2})$
in $L^2$.

\smallskip
\noindent\emph{Parallel lines.}
Here $M_{ij,\ell}(t)=t+\tau$ with
$\tau=\ell(a_j-a_i)/\ell(v_i)$. Its distribution on $B$ has maximum
atom $O_\delta(1/p)$, since the numerator and denominator are
independent before restriction. For any probability measure $\nu$
on a finite abelian group $A$, the multipliers
$\lambda_\chi=\sum_{a\in A}\nu(a)\chi(a)$ of translation averaging
satisfy
\begin{equation}\label{eq:mult}
 \sum_{\chi}|\lambda_\chi|^2=|A|\sum_a\nu(a)^2
          \le |A|\max_a\nu(a).
\end{equation}
For the law of $\tau$ on the additive group this is bounded.
By~\eqref{eq:add}, Parseval bounds the squared norm of the
nonconstant part by
\[
 \max_{\xi\ne0}|C_i(\xi)|^2\sum_\chi|\lambda_\chi|^2=o(1).
\]

\smallskip
\noindent\emph{Lines meeting at $z$.}
Now
\[
 M_{ij,\ell}(t)=c_{zi}+\lambda(t-c_{zj}),\qquad
 \lambda=\ell(v_j)/\ell(v_i).
\]
On $\G$ the law of $\lambda$ again has maximum atom $O_\delta(1/p)$,
by independence of the two unrestricted slopes. The Fourier
coefficient of $u\mapsto w_i(c_{zi}+u)$ at $\chi\ne1$ is
$p A_{zi}(\overline\chi)/(p-1)$. Equations~\eqref{eq:largeorder}
and~\eqref{eq:mult} show that the averaged contribution of characters
of order $>q$ is $o(1)$ in $L^2(\G)$. Each retained character has
order dividing $h=\gcd(p-1,H_0)$, so it factors through
$Q=\G/H$ for the subgroup $H$ of index $h$. There are at most
$H_0$ retained characters. Each coefficient is bounded by $m$ in
absolute value and conjugate pairs are retained together. Omitting
the value at $t=c_{zj}$ costs $O_{m,\delta}(p^{-1/2})$ in normalized
$L^2(\F)$.

Combining these facts in~\eqref{eq:pull} gives bounded real constants
$\beta_j$ and uniformly bounded real functions $F_{zj}$ on $Q$ with
\begin{equation}\label{eq:approx}
 \left\|w_j(t)-\beta_j-
     \sum_{z\in Z_0\cap L_j} F_{zj}((t-c_{zj})H)\right\|_2=o(1).
\end{equation}
At an omitted argument assign the corresponding term value zero.
All bounds in this step depend only on $m,\delta$.

\subsection{Step 4. Integrality, compatibility and exact recovery}
Pass to a further subsequence with fixed $h$ and identify all $Q$ with
one cyclic group. The bounded constants and the finitely many table
entries in~\eqref{eq:approx} have simultaneous limits, denoted by
$\beta_j^*$ and $F_{zj}^*$. Replacing them by their limits still
gives an $o(1)$ error. For any line $L_j$, the parameters $c_{zj}$
are distinct. By Lemma~\ref{lem:patterns}, each choice of labels
$(u_z)_{z\in Z_0\cap L_j}$ occurs on a fraction
$h^{-|Z_0\cap L_j|}+O_D(p^{-1/2})$ of its parameters. In particular,
\[
 \beta_j^*+\sum_{z\in Z_0\cap L_j}F_{zj}^*(u_z)\in\{0,\ldots,m\}
       \qquad\text{for every tuple}.
\]
Otherwise the error on a positive fraction of the line would stay
bounded away from zero. Put
\[
 g_{zj}=F_{zj}^*-\min F_{zj}^*,\qquad
 r_j=\beta_j^*+\sum_{z\in Z_0\cap L_j}\min F_{zj}^* .
\]
The minimum tuple gives $r_j\in\Z_{\ge0}$. Varying a single entry
from its minimum shows that each $g_{zj}$ is nonnegative integral.

Construct a provisional multiset $S'$ from the $r_j$ whole lines
and the off-center contributions $g_{zj}$, omitting a term only at
its own center. On the parameter lines, the new integer functions
agree with the assigned $w_j$ at all but $o(p)$ positions in total.
Indeed, off the bounded set of centers each disagreement costs at least
one in squared error. Consequently for each $\ell\in B$ we have
$S'_\ell(y)=m$ outside $o(p)$ exceptional values, with a bound uniform
over $\ell$.

Fix such an $\ell$, write $s_i=\ell(v_i)H$, and set
\[
 G_{z,\ell}(u)=\sum_{i\in I_z}g_{zi}(u/s_i),\qquad
 R=\sum_i r_i .
\]
Away from the projected centers the fiber count is
\[
 S'_\ell(y)=R+\sum_{z\in Z_0}G_{z,\ell}((y-\ell(z))H).
\]
Every joint label pattern occurs on a positive fraction of fibers,
uniformly for $\ell\in B$, by Lemma~\ref{lem:patterns} and the
distinctness of the images $\ell(z)$. No pattern can be entirely
exceptional. Thus $R+\sum_z G_{z,\ell}(u_z)=m$ for every tuple.
Varying one coordinate forces each $G_{z,\ell}$ to be constant,
with value
\[
 b_z=\sum_{i\in I_z}\E_{u\in Q}g_{zi}(u)
\]
independent of $\ell$. These numbers are nonnegative integers and
$R+\sum_z b_z=m$. Discard zero pencils, whose tables vanish.
Every remaining pencil uses at least two lines, since a lone table
would be constant with minimum zero.

Add $b_z$ copies of each center to $S'$ and call the result $S''$.
For every $\ell\in B$, the pencil at $z$ contributes $b_z$ on all
fibers off $\ell(z)$ by~\eqref{eq:compat}, and exactly $b_z$ on
$\ell(z)$ by construction. Together with the whole lines this gives
$S''_\ell=m$ on every fiber. In particular $|S''|=mp$.

Finally $w=w_S-w_{S''}$ has support of size $o(p)$ and integer values
of absolute value at most $m$, since both multisets are uniform on
$B$. Its fiber sums vanish there. By~\eqref{eq:Bdensity} and
Lemma~\ref{lem:moments}, its moments through degree
$\lfloor\delta p/3\rfloor$ vanish in $\F$. To detect a nonzero value,
take one affine linear factor through each other support point and
nonzero at the chosen point, and multiply the factors. This polynomial
has degree $o(p)$ and gives a nonzero weighted sum for large $p$.
The contradiction shows $S=S''$, excluding the proposed sequence of
failures. This argument never fixes the ambient dimension.

\subsection{The converse and the error term}
For the data of Theorem~\ref{thm:B}, exclude forms with a zero
supporting slope or two coincident projected centers. They comprise
$O_D(1/p)$ of all nonzero forms, since there are at most
$\binom D2$ distinct centers. For every remaining form and all
large $p$, uniformity is \emph{equivalent} to~\eqref{eq:compat}
for $s_i=\ell(v_i)H$. Sufficiency follows by adding the individual
fiber counts. For necessity, uniformity off the projected centers
and the occurrence of every joint pattern show that $G_{z,\ell}$
is a constant, say $d_z$, and $R+\sum_z d_z=m$. On the fiber
$\ell(z)$ its contribution changes from $d_z$ to $b_z$, while all
others stay constant. Therefore $b_z=d_z$ for every $z$. This
argument does not assume compatibility in advance.

Lemma~\ref{lem:patterns} assigns probability $h^{-a}+O_D(p^{-1/2})$
to each tuple of labels on the $a$ different directions, conditional
on nonzero slopes. Summing over the $N_Q$ successful tuples and
restoring the exceptional forms proves~\eqref{eq:prob}, since
$h^a\le H_0^D$. This finishes the proof of Theorem~\ref{thm:B}.

\section{Two pencils sharing a line}\label{sec:examples}

Let $p\ge7$ be prime, let $H$ be the nonzero squares, and work in
$\F^3$. For $v=e_2$ or $e_3$, consider the multiset sum
\begin{equation}\label{eq:shared}
 \bigl(\{0\}\cup H e_1\cup H e_2\bigr)
 \ +\ \bigl(\{e_1\}\cup(e_1+H e_1)\cup(e_1+H v)\bigr).
\end{equation}
Here $+$ between parentheses denotes addition of weights. Each
pencil has mass $p$, and both use the line $\F e_1$. Write
$(a,b,c)$ for the coefficients of $\ell$ and $d=\ell(v)$.
The exact test for goodness is
\begin{equation}\label{eq:squares}
 abd\ne0,\qquad bH=dH\ne aH .
\end{equation}
Indeed, a zero slope on a used ray already puts $(p-1)/2>2$ points
on one fiber. With nonzero slopes, write $\chi$ for the quadratic
character. The first pencil has fiber counts
$1+(\chi(a)+\chi(b))\chi(y)/2$, and the second has counts
$1+(\chi(a)+\chi(d))\chi(y-a)/2$. Each nonzero excess coefficient
is $\chi(a)$. At $y=0$ the second excess must vanish, and at $y=a$
the first must vanish. This proves~\eqref{eq:squares} in both
directions, without an asymptotic error.

Normalize $a=1$. For $v=e_3$ the two remaining coefficients are
independently nonsquare, giving $(p-1)^2/4$ good projective forms.
For $v=e_2$ the second condition repeats the first and $c$ is free,
giving $p(p-1)/2$. The limiting densities are $1/4$ and $1/2$,
respectively. Sampling new independent scalars at each center in
the latter example would incorrectly give $1/4$.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$p$ & All projective forms & $v=e_3$ & $v=e_2$\\
\midrule
13 & 183 & 36 & 78\\
17 & 307 & 64 & 136\\
23 & 553 & 121 & 253\\
31 & 993 & 225 & 465\\
\bottomrule
\end{tabular}
\end{center}

\section{Spanning sets and the arithmetic of the maximum}\label{sec:extreme}

\subsection{Concurrence and the placement bound}
When $m=1$, the integer budget in~\eqref{eq:decomp} leaves just one
whole line or one pencil with $b_z=1$. In the second case each
off-center table takes only the values zero and one by
\eqref{eq:compat}. Translating the center to zero and dropping
empty rays, we have
\begin{equation}\label{eq:rays}
 S=\{0\}\cup\bigcup_{i=1}^k v_i A_i,\qquad
 A_i\subseteq\G,\qquad \sum_i|A_i|=p-1,
\end{equation}
where each $A_i$ is a nonempty union of $H$-cosets and the directions
are distinct. A good form must have every slope nonzero, since the
center is occupied. It is good exactly when the sets
$\ell(v_i)A_i$ partition $\G$.

\begin{lem}\label{lem:placement}
Let $A_1,\ldots,A_k$ be nonempty subsets of a finite abelian group
$G$, with $\sum_i|A_i|=|G|$. Order the densities
$b_i=|A_i|/|G|$ decreasingly. The probability $P$ that independent
uniform translates partition $G$ satisfies
\begin{equation}\label{eq:placement}
 P\le\prod_{j=1}^k\left(1-\sum_{i<j}b_i\right)\le k!/k^k .
\end{equation}
Equality with $k!/k^k$ holds exactly for single cosets of a common
subgroup of index $k$.
\end{lem}

\begin{proof}
Given pairwise disjoint placements of the first $j-1$ sets, a fixed
point of the next set must avoid their union. It is uniform in $G$,
giving the first bound by successive conditioning. The sum of the
largest $j-1$ densities is at least $(j-1)/k$, giving the second.

Equality requires all densities $1/k$. If $k\ge2$, any chosen pair
can now be placed first. With $A_i$ fixed, the forbidden translations
of $A_j$ form $A_i A_j^{-1}$ in multiplicative notation. Equality
at the second step requires
\[
 |A_i A_j^{-1}|=|A_i|=|A_j|.
\]
Hence the translates $A_i a^{-1}$ for $a\in A_j$ all coincide.
The stabilizer of $A_i$ has at least $|A_j|$ elements and at most
$|A_i|$, since $A_i$ is a union of its cosets. Thus both sets are
single cosets of this stabilizer. Keeping $i$ fixed gives the same
subgroup for every $j$. Conversely, the $k$ translated cosets must
have distinct labels among $k$ possibilities, with probability
$k!/k^k$. For $k=1$ the claim is immediate.
\end{proof}

\begin{proof}[Proof of the sharp bound in Theorem~\ref{thm:C}]
Fix $n$ and write $c_k=k!/k^k$. The target in~\eqref{eq:maximum}
corresponds to density $c_n(p-1)^n/(p^n-1)$, which tends to $c_n$.
It suffices to consider $\gamma(S)\ge c_n/2$ for large $p$.
Apply Theorem~\ref{thm:B} with $\delta=c_n/2$. Spanning excludes
a whole line and forces $k\ge n$ in~\eqref{eq:rays}. The number of
rays and the index of $H$ are bounded in terms of $n$.

Under independent uniform scalings of the $A_i$, success depends
only on the quotient labels. By~\eqref{eq:prob} and
Lemma~\ref{lem:placement}, $\gamma(S)\le c_k+O_n(p^{-1/2})$.
Since $c_{k+1}/c_k=(k/(k+1))^k<1$, the case $k>n$ has a fixed
gap from $c_n$, proving strict inequality for large $p$.

For $k=n$ the $v_i$ form a basis. The nonzero slope tuples now occur
exactly once each among linear forms, so
\[
 |\U(S)|=\frac{(p-1)^n}{p-1}\,P\le (p-1)^{n-1}c_n .
\]
Equality in Lemma~\ref{lem:placement} requires $n\mid p-1$ and
cosets of the unique subgroup of index $n$. Absorbing their
representatives into the basis vectors gives the asserted affine
classification. Conversely there are $n!$ assignments of distinct
cosets and $((p-1)/n)^n$ choices of slopes realizing each, giving
equality after division by $p-1$.
\end{proof}

\subsection{A cyclic formula for all primes}
For a positive integer $h$ let $P_n(h)$ be the maximum partition
probability in Lemma~\ref{lem:placement} for $G=\Z/h\Z$ and
$k\ge n$, retaining the nonemptiness and total-size conditions.
Use zero when there is no such family.

\begin{prop}\label{prop:cyclic}
For every fixed $n\ge2$,
\begin{equation}\label{eq:cyclic}
 R_n(p)=\max_{h\mid p-1} P_n(h)+o_n(1)
\end{equation}
as $p$ tends to infinity through primes.
\end{prop}

\begin{proof}
Fix $\eta>0$. When $R_n(p)\ge\eta$, the pencil description and
\eqref{eq:prob} give the upper bound by the right-hand maximum plus
$O_\eta(p^{-1/2})$. We explain why the reverse comparison works
even if a maximizing quotient has large order.

Suppose a configuration on $\Z/h\Z$ succeeds with probability
at least $\eta$. Equation~\eqref{eq:placement} bounds $k$ in terms
of $\eta$ since $k!/k^k\to0$. Let $\chi$ be a character of order
$d>1$ having a nonzero Fourier coefficient on at least one of the
indicators, say $\1_{A_j}$. For a partition the sum of the translated
coefficients must vanish. After fixing all other shifts, this forces
one prescribed character value on the shift of $A_j$, an event of
probability at most $1/d$. Hence $d\le1/\eta$. Fourier inversion
shows that all sets are unions of cosets of the intersection of the
kernels of their occurring characters. By cyclicity its index $h'$
divides both $h$ and $\lcm(1,\ldots,\lfloor1/\eta\rfloor)$. Passing
to this quotient preserves the success probability exactly.

If $h\mid p-1$, realize the quotient of order $h'$ in $\G$.
Pull back the sets to $\G$ and put them on $k$ distinct rays spanning
$\F^n$, including the origin once. Such rays exist for large $p$,
since $n\le k$ and $k$ is bounded. This gives a spanning $p$-set.
Lemma~\ref{lem:patterns} gives the prescribed partition probability
up to $O_\eta(p^{-1/2})$, including the loss from zero slopes.
Thus whenever either side without the error in~\eqref{eq:cyclic}
exceeds $\eta$, it is at most the other side plus $O_\eta(p^{-1/2})$.
Letting $\eta$ decrease proves the formula.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:C}]
Dirichlet's theorem on primes in arithmetic progressions and the
examples for $p\equiv1\pmod n$ give $\limsup_p R_n(p)=n!/n^n$
by~\eqref{eq:maximum}. If $n\ge3$ and $R_n(p)$ stays bounded below
on a subsequence, Theorem~\ref{thm:B} gives a bounded divisor of
$p-1$ of size at least $n$, since the quotient must accommodate
at least $n$ nonempty parts. This is impossible under the stated
divisor condition. For an explicit choice of a sequence, take
successively larger primes
\[
 p_j\equiv-1\pmod{\lcm(1,\ldots,j)}
\]
by Dirichlet's theorem. Any $d\le j$ dividing $p_j-1$ also divides
$p_j+1$, hence divides $2$. Thus $\liminf_p R_n(p)=0$ for $n\ge3$.
For $n=2$ the density tends to $1/2$ along all primes.
\end{proof}

\section{Scope and an energy sieve}\label{sec:limits}

\subsection{Two limitations}
The prime-field hypothesis matters even for a line cover. For a
prime $s$ put $q'=s^2$ and take the graph $(x,x^s)$ over
$\mathbb F_{q'}$. The map $x\mapsto ax+bx^s$ is additive. It fails
to be bijective precisely when it has a nonzero root. The image of
$x\mapsto x^{s-1}$ on the multiplicative group has size $s+1$, so
$q'-s$ of the $q'+1$ projective forms are good. Each affine line
contains at most $s$ graph points by the polynomial root bound.
The graph is a two-dimensional vector space over $\mathbb F_s$,
and the cosets of a one-dimensional $\mathbb F_s$-subspace lie in
$s$ parallel ambient lines. The minimum cover size is therefore $s$.

Some density assumption is also necessary. In odd characteristic
the prime-field parabola $(t,t^2)$ projects bijectively onto its
first coordinate but has at most two points on any line.

\subsection{A necessary sieve for additive constructions}
For a set $A$ in $\F^r$ write
\[
 \widehat{\1_A}(\ell)=\sum_{x\in A}e_p(\ell(x)),\qquad
 E_r(A)=\sum_{y\in\F^r}(\1_A^{*r}(y))^2,
\]
where convolution uses counting measure. A Fourier zero forces the
fiber counts to be constant. Indeed, the polynomial whose coefficients
are these counts in order $0,\ldots,p-1$ vanishes at a primitive
$p$th root of unity. Its degree is at most $p-1$, and the minimal
polynomial is $1+X+\cdots+X^{p-1}$. The converse follows by summing
the roots of unity.

\begin{cor}[Necessary sieve]\label{cor:energy}
Fix $r\ge2$, $C>0$ and $0<\delta\le1$. For sufficiently large $p$,
if $0<|A|\le Cp$ and $\widehat{\1_A}$ vanishes on at least a
$\delta$ fraction of nonzero forms, then
\[
 E_r(A)\ge\delta^{2r}p^{2r-1}.
\]
Consequently, if $A_1,\ldots,A_r$ are nonempty sets of sizes at
most $Cp$ and $\1_{A_1}*\cdots *\1_{A_r}$ is constant on $\F^r$,
then $\max_i E_r(A_i)\ge r^{-2r}p^{2r-1}$. The same conclusion holds
for bounded positive constant multiplicity without the size bound.
\end{cor}

\begin{proof}
A zero gives $|A|=mp$ with $1\le m\le C$. Uniformly over this
finite range, Theorem~\ref{thm:A} gives a line containing at least
$\delta p$ points of $A$. Their ordered $r$-sums are confined to
an affine line. Cauchy--Schwarz proves the first bound. For constant
convolution every nonzero frequency is a zero of some factor, so
take $\delta=1/r$ for one factor.

If the multiplicity is $1\le\lambda\le C_0<p$, then
$\prod_i|A_i|=\lambda p^r$. A size at least $p^2$ gives energy
at least $p^{4r}/p^r$ by Cauchy--Schwarz on the whole space.
Otherwise each size has $p$-adic valuation at most one, and their
valuations sum to $r$. Thus every size is a multiple of $p$ and at
most $C_0p$, reducing to the preceding case.
\end{proof}

The coordinate lines attain the exponent $2r-1$. Conversely at the
scale $|A|=O(p)$, $E_r(A)=O(p^r)$ for nonempty $A$, the proportion
of nonzero frequencies with zero Fourier coefficient must tend to
zero. This is only a necessary sieve. It supplies no integer basis
theorem, and plain coverage permits very different behavior.

For example, for $p\equiv3\pmod4$ let
$A=\{(x,\pm x^2):x\in\F\}$. Then $A+A=\F^2$. For a target
$(u,v)$ with $u\ne0$, solve $x+y=u$ and $x-y=v/u$ using opposite
signs on the squares. For $u=0$, the values $\pm2x^2$ exhaust
$\F$. Each single parabola has energy $2p^2-p$ since two power
sums determine the unordered pair. For a direct bound, partition
$A$ into disjoint subsets $A_+,A_-$ of the two parabolas, assigning
the origin once. Each self-convolution has squared norm at most
$2p^2-p$. The same holds for the mixed convolution by Cauchy--Schwarz
applied to the two difference-count functions. The triangle inequality
for the four ordered convolutions gives $E_2(A)\le16(2p^2-p)$.
The origin has $2p-1$ representations, so the counts are nonconstant
for $p\ge7$.

\section{Finite checks}

The companion \texttt{verify\_certificates.py} uses exact arithmetic.
It tests three power graphs and all $16\,936$ graphs for $p=2,3,5,7$
modulo subtraction of the affine interpolant at $0,1$. This affine
change preserves both the moment index and the least equation degree.

For the $3$ by $4$ grid over $\mathbb F_{17}$ with coordinates
$(u+3v,v)$, $0\le u<3$, $0\le v<4$, the determinant in
Proposition~\ref{prop:plane} is $10P_0^2$. For $F=Y(Y-X)$ over the same field take
$(0,0),(1,0),(2,0),(3,3),(4,4)$ with weights $2,-2,1,-4,3$.
Then $\det M=10XP_0$ and $Q(0,Y)=14Y$, giving rank one at the node.

For $C$ the union of $y=x^2$ and $xy=1$ over $\mathbb F_{17}$,
$274$ of $5\,202$ admissible hyperplanes miss both affine layers.
The computed second moment is $137/2601$. Further tests cover the affine group estimate, extremizers in
dimensions two through six, all $4\,072$ form tests in
Section~\ref{sec:examples}, $258$ cyclic configurations and the
examples in Section~\ref{sec:limits}. The asymptotic assertions
rest on the proofs above.

\section*{Disclosure}
Generative AI tools assisted with the manuscript and finite checks.
The author takes full responsibility for the content.

\end{document}